\documentclass[11pt,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,mathtools,booktabs,graphicx}
\usepackage[letterpaper,textwidth=6.04in,textheight=8.78in,
            hcentering,top=1.07in,headheight=14pt,headsep=17pt,footskip=24pt]{geometry}
\ifXeTeX
  \usepackage[mathrm=sym,mathit=sym,mathbf=sym,mathsf=sym,mathtt=sym]{unicode-math}
\fi
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{16,55,90}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 bookmarksopen=false,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Prime rigidity under near-full divisibility tests and the cost of sparse changes},
 pdfsubject={Analytic number theory and sieve methods},
 pdfauthor={Changlong Du, Zixi Li, Yu Peng},
 pdfkeywords={asymptotic sieve, parity problem, prime rigidity, divisibility tests, reflected primes, Banach algebras}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\allowdisplaybreaks[1]
\title[Prime rigidity under divisibility tests]{Prime rigidity under near-full divisibility tests\\ and the cost of sparse changes}
\author{Changlong Du}
\author{Zixi Li}
\author{Yu Peng}
\hypersetup{bookmarksdepth=2}
\date{}

\begin{document}
\ifXeTeX\renewcommand{\setminus}{\mathbin{\backslash}}\fi
\begin{abstract}
Let $L=\log X$ and $T=\sqrt L$. A complex perturbation bounded by one
on $[X/3,2X]$, of absolute mass $O(X/T)$, cannot change the von
Mangoldt sum by a positive proportion of $X$ if the total absolute
divisibility error through $Xe^{-T}$ is at most $X/L^{60}$.
We develop a proof using ordered prime markings, a common bounded
functional and an entire function in a quotient Banach algebra.
On rows $n=M-p$ with $p$ prime we give a separate normalization
and a uniform formula for parity on rough integers. This yields
a lower bound in measure for the cost of erasing prime pairs.
The argument supplies no individual binary Goldbach lower bound.
\end{abstract}
\maketitle
\markboth{C. Du, Z. Li, and Y. Peng}{Prime rigidity under divisibility tests}

\begingroup
\hypersetup{linkcolor=black}
\linespread{1.22}\selectfont
\tableofcontents
\endgroup
\clearpage

\newcommand{\scN}{\mathcal N}
\newcommand{\scA}{\mathcal A}
\newcommand{\scB}{\mathcal B}
\newcommand{\scP}{\mathcal P}
\newcommand{\scE}{\mathcal E}
\newcommand{\scsig}{\mathfrak S}
\newcommand{\scunit}{\mathbf 1}
\newcommand{\sci}{\mathrm i}
\newcommand{\scrad}{\operatorname{rad}}
\newcommand{\scRe}{\operatorname{Re}}
\newcommand{\scsupp}{\operatorname{supp}}

\section{The stability question}
Write $L=\log X$, $T=\sqrt L$, $D=\lfloor Xe^{-T}\rfloor$ and
\[
 A_d(a)=\sum_{d\mid n}a(n),\qquad
 \mathcal R(a)=\sum_{d\le D}|A_d(a)|,\qquad
 B(a)=\sum_n a(n)\Lambda(n).
\]
Here $n$ ranges over positive integers and $\Lambda$ is the von
Mangoldt function. The sum defining $\mathcal R$ includes $d=1$.
We take all data anew at each $X$.

\begin{theorem}[Integer stability]\label{th:integer}
Suppose $a$ is complex, $|a|\le1$, $\scsupp(a)\subset[X/3,2X]$
and $\mathcal R(a)\le X/L^{60}$. For each fixed real $s\ge1$,
uniformly over these sequences,
\begin{equation}\label{eq:slope}
 \frac TX\sum_n a(n)\sum_{d\mid n}\mu(d)(X/d)^{-s/T}
       =-\frac{s}{X}B(a)+o_s(1).
\end{equation}
Consequently, for any fixed $C>0$,
\[
 \sum_n|a(n)|\le CX/T\quad\Longrightarrow\quad B(a)=o_C(X).
\]
\end{theorem}

The trivial estimate $|B(a)|\le \log(2X)\sum|a|$ stops at mass
$o(X/L)$. The sign pattern in Selberg's parity example
\cite[Section 1]{FI98} shows why a size restriction matters.
Indeed, put $\lambda(n)=(-1)^{\Omega(n)}$, counting multiplicity,
and restrict $a=\lambda$ to the stated interval.
The classical prime number theorem error estimate for the
M\"obius sum \cite{Davenport} gives
$\sum_{n\le y}\lambda(n)\ll_A y/(\log y)^A$ for any fixed $A$.
Use $\lambda(n)=\sum_{m^2\mid n}\mu(n/m^2)$, splitting at $m=y^{1/4}$.
Complete multiplicativity gives
\[
 \mathcal R(a)\ll_A X\sum_{d\le D}\frac{1}{d(\log(X/d))^A}
          \ll_A XL^{1-A/2}.
\]
Take $A=126$. Yet $B(a)=-(5/3+o(1))X$ and
$\sum|a|=(5/3+o(1))X$. This leaves open the size of the gap
between $X/T$ and $X$. In particular, the proof below concerns
stability of signed differences. Positive prime-detection theorems
with additional bilinear hypotheses address a different question
\cite{FI98,Opera}.

\subsection{A second normalization}
For even $M\in[X,2X]$ let
\[
 I_M=(M/3,2M/3),\qquad
 \scN_M=\{n\in I_M\cap\mathbb Z:M-n\ \text{is prime}\},
 \qquad G(M)=\#(\scN_M\cap\mathbb P).
\]
Both coordinates lie in $I_M$. Ordered pairs are counted, the
diagonal once. Put
\[
 \sigma_0=2\prod_{q>2}\left(1-\frac1{(q-1)^2}\right),\qquad
 \sigma=\scsig(M)=\sigma_0\prod_{\substack{q\mid M\\q>2}}\frac{q-1}{q-2},
\]
with $q$ prime. In particular $\sigma\ge\sigma_0>0$.
Write $P^-(n)$ for the least prime divisor of $n$ and $\gamma$
for Euler's constant.

\begin{theorem}[One centre]\label{th:row}
Suppose $w$ is complex, supported on $\scN_M$, with
$|w|\le1$ and $\mathcal R(w)\le X/L^{70}$.
For every fixed $\eta>0$, uniformly in $M,w$,
\begin{equation}\label{eq:rough}
 \sum_{P^-(n)>e^{\eta T}}w(n)\lambda(n)
   =-\frac{e^{-\gamma}}{\eta T} B(w)
        +o_\eta\left(\frac{\sigma X}{LT}\right).
\end{equation}
If also $\sum|w|\le C\sigma X/(LT)$, then
$B(w)=o_C(\sigma X/L)$. In particular, if $w(n)=-1$ on every
prime in $\scN_M$, the existence of such a change forces
$G(M)=o_C(\sigma X/L^2)$.
\end{theorem}

\begin{corollary}[Cost at typical centres]\label{co:typical}
Let $v:\scN_M\to[0,2]$ be chosen after seeing all rows.
Extend $w=v-1$ by zero off $\scN_M$. Suppose that
\[
 \mathcal R(w)\le X/L^{70},\qquad
 \sum_{n\in\scN_M\cap\mathbb P}v(n)\le X/L^3.
\]
For fixed $\eta,H>0$, outside $O_H(X/L^H)$ even centres, all such
choices satisfy
\[
 \sum_{\substack{n\in\scN_M\\ P^-(n)>e^{\eta T}}}
       |v(n)-1-\lambda(n)|=o_{\eta,H}(\sigma X/(LT)).
\]
For each fixed $C,H>0$, outside $O_{C,H}(X/L^H)$ centres,
every such choice costs
\[
 \#\{n\in\scN_M:v(n)\ne1\}\ \ge\ \sum_n|w(n)|\
        >\ C\sigma X/L^{3/2}.
\]
\end{corollary}

Record 285c5cf8a0ef040b of \cite{S209rows} gives the rough-set
conclusion and its exceptional-set bound. We derive them here
by matching two counts. Record 628bf387420aaa1a treats exact
erasure by aggregation and gives a density-zero exceptional set.

For full erasure the minimum cost, set to $+\infty$ when infeasible,
thus diverges in measure after division by $\sigma X/L^{3/2}$.
The threshold $X$ may depend on $C,H$. No rate of divergence
is asserted. Section~\ref{sec:tuples} gives an additional
absolute error estimate over actual prime tuples.

\section{An analytic rigidity lemma}\label{sec:analytic}
We first isolate the part of \cite{S209core} that requires control
of the whole quotient norm. Set $d\nu(t)=dt/t$ on $(0,\infty)$
and $f_s(t)=e^{-t}-e^{-st}$ for $\scRe s>0$.

\begin{lemma}\label{lem:spectrum}
Let $\scB$ be a nonzero commutative complex Banach algebra with
$\|\scunit\|=1$, and $Z:L^1(\nu)\to\scB$ a linear contraction.
If $H(s)=\exp Z(f_s)$ extends to an entire function satisfying
$H(0)=0$ and $\|H(s)\|\le C e^{C|s|}$, then
\[
 Z(f)=\scunit\int f\,d\nu,\qquad H(s)=s\scunit.
\]
\end{lemma}

\begin{proof}
Write $B_*(f)=\scunit\int f\,d\nu-Z(f)$, $b_j(t)=t^j e^{-t}$.
The singularity of $K(z)=H(1-z)/(1-z)$ at $1$ is removable.
This entire function still has exponential type. For $|z|<1$,
\begin{equation}\label{eq:Kseries}
 K(z)=\exp\left(\sum_{j\ge1}B_*(b_j)\frac{z^j}{j!}\right)
\end{equation}
by $\int b_j\,d\nu=(j-1)!$. Also, for $f\ge0$ and $v\ge0$,
\begin{equation}\label{eq:contraction}
 \|\exp(-vB_*(f))\|\le e^{-v\int f\,d\nu+v\|Z(f)\|}\le1 .
\end{equation}

For a character $\chi$, the Taylor series of
$\chi(K(z))\overline{\chi(K(\bar z))}$ is the formal exponential
of $\sum q_j z^j$ with $q_j=2\scRe\chi(B_*(b_j))/j!\ge0$.
Characters have norm one by the Neumann series. If $q_2>0$,
coefficient comparison bounds the entire product from below
by $\exp(q_2r^2)$ at every $r>0$, contradicting exponential
type. Thus $q_2=0$. Write $\chi Z(f)=\int f\phi\,d\nu$ with
$|\phi|\le1$. Since $b_2>0$, equality forces $\phi=1$ almost
everywhere. Hence $\chi B_*=0$ and $\chi(K(z))=1$ everywhere.

Each spectrum in $\scB$ is exactly the set of character values.
Indeed a nonunit belongs to a maximal ideal, closed by the
Neumann series, and the quotient is a complex Banach division
algebra. Nonemptiness of spectra there follows by applying
Liouville's theorem to the resolvent, so each element is scalar.
It follows that $K$ is everywhere invertible. Integrate $K'K^{-1}$
from zero to obtain an entire $A$ with $A(0)=0$, $\exp A=K$
by commutativity. By \eqref{eq:Kseries},
\[
 A(z)=\sum_{j\ge1} B_*(b_j)z^j/j!
\]
now converges in algebra norm everywhere. Character values
alone still allow quasinilpotent terms.

Fix $0<a<b$, $U=B_*(1_{[a,b]})$, $c=e^{-b}/4$.
For large real $r$ the increasing partial sums
$\sum_{j=1}^m b_j r^j/j!$ dominate $ce^{ar}1_{[a,b]}$
for all sufficiently large $m=m(r)$ and thereafter, by
uniform convergence on $[a,b]$. Apply \eqref{eq:contraction}
to the finite difference and then pass to the algebra limit.
We get $\|\exp(-A(r)+ce^{ar}U)\|\le1$. Consequently
$\|\exp(ce^{ar}U)\|\le\|K(r)\|\ll e^{Cr}$.
For some integer $m\ge0$ we therefore have
\[
 \|\exp(vU)\|\ll(1+v)^m,\qquad \|\exp(-vU)\|\le1\qquad(v\ge0).
\]
Here no infinite positive series at $r>1$ was integrated in
$L^1(\nu)$.

The spectrum of $U$ is $\{0\}$. In each open half-plane the
Laplace integral for $R(z)=(z\scunit-U)^{-1}$ gives
$\|R(z)\|\ll|\scRe z|^{-m-1}$ for $0<|\scRe z|\le1$.
On the left use $-\int_0^\infty e^{vz}\exp(-vU)\,dv$.
For $n>m$ and $0<h<1$, expanding on a larger circle gives
\begin{equation}\label{eq:contour}
 \frac1{2\pi\sci}\int_{|z|=h}z^n(1+z^2/h^2)^{m+1}R(z)\,dz
   =\sum_{j=0}^{m+1}\binom{m+1}{j}h^{-2j}U^{n+2j}.
\end{equation}
On the small circle $|1+z^2/h^2|=2|\scRe z|/h$, so the left
side is $O(h^{n-m})$, with the two imaginary points harmless.
The right side is a polynomial in $h^{-2}$ tending to zero.
Thus $U^n=0$. The bounded polynomial $\exp(-vU)$ is constant
on $v\ge0$, forcing $U=0$. Interval step functions are dense,
so $B_*=0$. Finally $\int f_s\,d\nu$ has derivative $1/s$ and
vanishes at $1$. Exponentiating proves the lemma.
\end{proof}

\section{Positive majorants for the two normalizations}\label{sec:majorant}
We use two settings indexed by $\epsilon=0,1$. For $\epsilon=0$
take $\scN=[X/3,2X]\cap\mathbb Z$, $W=1$. For $\epsilon=1$ take
$\scN=\scN_M$, $W=L/\sigma$. In either case let $a$ be supported
on $\scN$ with $|a|\le W$. The second setting will use $a=Ww$,
which can exceed one in magnitude.

Put $u_q=(\log q)/T$, $z_s(t)=1-e^{-st}$ and
$K_*(P)=\prod_{q\mid P,\,q>2}q/(q-2)$.
The following common estimate combines the ordinary and reflected
majorants of \cite{S209core,S209rows}.

\begin{lemma}\label{lem:maj}
Suppose $A\ge2$, $0\le b(q)\le C_*e^{-u_q}\min(1,Au_q)$ and
$g(q)=z_1(u_q)+b(q)$. For integers $1\le P\le X^{0.55}$,
\begin{equation}\label{eq:maj}
 W\sum_{\substack{n\in\scN\\P\mid n}}
      \prod_{\substack{q\mid n\\q\nmid P}}g(q)
 \ll_{C_*} A^{B_*}K_*(P)\frac{X}{PT},
\end{equation}
where $B_*$ depends only on $C_*$. Products use distinct primes.
\end{lemma}

\begin{proof}
Start with $b=0$ and a forced multiple $J\le X^{0.60}$.
Write $n=Jm$. In the reflected case $(J,M)>1$ gives no rows,
since $M-n$ is a prime larger than $J$. Otherwise, set
$R=X^{1/40}$ and $z=R^{1/8}$. For each $q\le z$, $q\nmid J$,
forbid $m\equiv M/J\bmod q$ in the reflected case only.
For $q\le e^T$, $q\nmid J$, independently forbid $m=0\bmod q$
with probability $e^{-u_q}$ unless this class is already forbidden.
The number $\rho(q)$ of forbidden classes satisfies
$0\le\rho(q)\le2$, $\rho(q)<q$, since $M$ is even.
The survival probability on a valid row dominates its product of
$z_1$ factors. The only random quantities are the auxiliary choices.

For each realization the Selberg upper bound \cite{Opera} is
\[
 \ll (X/J)\prod_{q\le z}(1-\rho(q)/q)+R^6.
\]
Here is a derivation with uniform constants. Omit zero densities.
On squarefree integers built from the remaining primes put
$\beta(q)=\rho(q)/q$ and $h(q)=\beta(q)/(1-\beta(q))$,
extended multiplicatively. Restrict indices to $d\le R$ of this
form including one. Take $S=\sum_r h(r)$, $y_r=\mu(r)h(r)/S$,
$\beta(d)\xi_d=\sum_{d\mid r}\mu(r/d)y_r$.
Then $\xi_1=1$, $|\xi_d|\le d$. Square the sum of $\xi_d$
over $d$ supported on the forbidden classes hit by $m$.
The counting errors sum to $O(R^6)$ since each pair costs at
most $|\xi_d\xi_e|[d,e]$. The main density is
\[
 \sum_{d,e}\xi_d\xi_e\beta([d,e])
    =\sum_r y_r^2/h(r)=1/S
\]
by $1/\beta((d,e))=\sum_{r\mid(d,e)}1/h(r)$ and inversion.
In the full Euler product for $h$, the expected logarithm
of a sampled integer is at most
$2\sum_{q\le z}\log(q)/q=(1/4+o(1))\log R$.
Markov's inequality retains at least half the product up to $R$.

For ordinary integers the expected local product equals
$\prod_{q\le e^T,\,q\nmid J}(1-e^{-u_q}/q)\ll K_*(J)/T$.
For reflected rows it equals
\[
 \prod_{\substack{q\le z\\q\nmid J}}(1-1/q)
 \prod_{\substack{q\le e^T\\q\nmid JM}}
             (1-e^{-u_q}/(q-1))
 \ll \frac{K_*(J)\sigma}{LT}.
\]
Indeed Mertens' estimates and $1-e^{-u}\le u$ give a saving of
$T$ in the second product before omissions of odd primes.
Primes dividing $M$ cost at most $\sigma/\sigma_0$. An odd
prime dividing $J$ costs at most
$(1-1/q)^{-1}(q-1)/(q-2)=q/(q-2)$. In the ordinary setting
a missing factor at two costs at most two.
The error $WR^6=o(X/(JT))$ is admissible.

For general $b$, set $b(d)=\prod_{q\mid d}b(q)$ on squarefree
integers. Euler products give
\begin{equation}\label{eq:euler}
 \sum_{d\ {\rm squarefree}}\frac{K_*(d)b(d)}{d^{1-1/(2T)}}
       \ll_{C_*} A^{B_*}.
\end{equation}
In fact $K_*(q)\le3$ and the logarithm is bounded by a constant
times $\sum_q e^{-u_q/2}\min(1,Au_q)/q$.
Split at $1/A$ and $1$ in the $u_q$ variable. The first part
is bounded by $(A/T)\sum_{q\le e^{T/A}}\log(q)/q\ll1$,
the second by $O(1+\log A)$, and unit intervals in the tail
give a convergent geometric sum. For fixed $A$ the same argument
bounds $\sum_{u_q\notin[\alpha,U]}K_*(q)b(q)/q$ by
$O_{A,C_*}(\alpha+e^{-U/2})$ for $0<\alpha<1<U$.
Expand the product in \eqref{eq:maj} by the squarefree product $d$
of primes taking the $b$ term. Then $(d,P)=1$. For $d\le X^{0.04}$
use the base case at $J=Pd$ and \eqref{eq:euler}. For larger
$d$ count multiples trivially. The resulting bound
$O_{C_*}(WX A^{B_*}e^{-0.02T}/P)$ suffices.
\end{proof}

\section{All fixed marking orders on one subsequence}
For a fixed list $\mathbf h=(h_1,\ldots,h_k)$ of continuous
complex functions of compact support in $(0,\infty)$ define
\[
 J_{\mathbf h}(d)=\sum_{\mathbf p\mid d}^{*}\prod_i h_i(u_{p_i}),
 \qquad
 F_X(s,\mathbf h)=\frac TX\sum_d\mu(d)J_{\mathbf h}(d)A_d(a)
                  e^{-sy_d},\qquad y_d=\frac{\log(X/d)}T .
\]
A star means ordered, pairwise distinct prime divisors. The empty
list has $J=1$. Fixing the marked primes in the M\"obius expansion
gives, with $r(n)=\scrad(n)$ and $P=\prod_i p_i$,
\begin{equation}\label{eq:eulerexact}
 \begin{aligned}
 F_X(s,\mathbf h)
 &=\frac TX\sum_n a(n)(-1)^{\omega(n)}(r(n)/X)^{s/T}\\
 &\quad{}\times\sum_{\mathbf p\mid n}^{*}
  \prod_i h_i(u_{p_i})\prod_{\substack{q\mid n\\q\nmid P}}z_s(u_q).
 \end{aligned}
\end{equation}
The common scale $X$ permits use of $A_d(a)$.
The radical in the prefactor accounts for repeated prime factors.

Let $\scA$ be the $\ell^1$ sum of the symmetric spaces
$L^1(\nu^k)$, $k\ge0$, with scalar layer at zero. Multiply
tensors by tensoring and averaging over permutations. This is a
commutative Banach algebra since successive averages give the
full average and are contractive. Denote its degree-one embedding
by $\iota$ and write $c_{\mathbf h}=\prod_i\iota(h_i)$.
The span of these products is dense by approximation on rectangles.

\begin{lemma}\label{lem:marks}
Along a subsequence of any sequence of inputs there is
$\ell\in\scA^*$ such that, for every list and fixed
$\scRe s\ge1$,
\[
 F_X(s,\mathbf h)\longrightarrow\ell(c_{\mathbf h}\exp\iota(f_s)).
\]
For all real $\xi$, $|F_X(1+\sci\xi,\mathbf h)|
\ll_{\mathbf h}(2+|\xi|)^{B_*}$ with absolute exponent.
After omission of the prefactor $(r(n)/X)^{s/T}$ in
\eqref{eq:eulerexact}, the same limit rule holds with
$z_s$ replaced by $z_1+f$, $f(t)=e^{-t}-1_{t\le\eta}$,
and $f_s$ by $f$, for each fixed $\eta>0$.
\end{lemma}

\begin{proof}
Let $D_k(h)$ denote the right side of \eqref{eq:eulerexact} at
$s=1$, omitting the prefactor and using a general compactly
supported continuous $h(u_{p_1},\ldots,u_{p_k})$.
For a fixed support in $[a_0,b_0]^k$, $a_0>0$,
we have $P=X^{o(1)}$ and $K_*(P)=1+o(1)$ uniformly.
Lemma~\ref{lem:maj} at $b=0$ and Mertens' weak convergence
$\sum_p p^{-1}\delta_{u_p}\to\nu$ on compact positive intervals
give
\begin{equation}\label{eq:common}
 \limsup_X |D_k(h)|\le C_0\int |h|\,d\nu^k
\end{equation}
with the same $C_0$ for every fixed $k$. Indeed the price for
a tuple is at most $C_0/P$ for all sufficiently large $X$, and
we can then include repeated tuples in this upper bound.
There is no factorial loss. Diagonalize over countable dense
families in the compact tests at each degree. The limsup bound
extends convergence to all such tests and the resulting limits
to $L^1$ by continuity. Symmetry gives a single bounded functional
on $\scA$. Indicators of compact intervals are also allowed by
continuous approximation at their endpoints, using the majorant.
Only the limiting functional is evaluated on equivalence classes.

For $\scRe s\ge1$, $|f_s(t)|\le e^{-t}\min(2,|s-1|t)$.
Thus $z_1+2|f_s|$ satisfies Lemma~\ref{lem:maj} with
$A=2+|s-1|$, $C_*=4$. On the vertical line retain the
prefactor, whose modulus is at most $2^{1/T}$. Applying the
lemma to each tuple proves the frequency bound.
For fixed $s$ removing that factor costs $o_s(1)$.
Indeed for $n/r(n)\le e^{\sqrt T}$ it differs from one by
$O_s(T^{-1/2})$, paid for by the same estimate. For the rest
use, for each fixed $C_1\ge1$,
\[
 \sum_{n\le2X}\frac{(n/r(n))^{1/4}C_1^{\omega(n)}}n
  \le\prod_{q\le2X}\left(1+\frac{C_1}{q(1-q^{-3/4})}\right)
  \ll_{C_1} L^{O_{C_1}(1)} .
\]
A fixed power of $\omega(n)$ times bounded factors at each
prime is absorbed by $O(C_1^{\omega(n)})$ with $C_1$ large.
The loss $WT L^{O(1)}e^{-\sqrt T/4}$ tends to zero.

For either translation $f$ in the statement, $z_1+2|f|$
has an admissible majorant. For the step translation use
$C_*=4e^\eta$ and $A=2+\eta^{-1}$. First multiply $f$ by a
compactly supported cutoff $0\le\chi\le1$ on $(0,\infty)$.
In expanding $z_1+\chi f$
the term with $j$ extra prime marks is precisely
\[
 \frac1{j!}D_{k+j}\big((\otimes_i h_i)\otimes(\chi f)^{\otimes j}\big).
\]
Only the extra positions may be reordered freely. Terms with
$j>J$ cost $O_{f,\mathbf h}(2^{-J})$ by doubling their prices
and applying Lemma~\ref{lem:maj}. This proves the exponential
formula for the cutoff.

To remove it, take $\chi=1$ on $[\alpha,U]$. Telescope at an
unmarked prime $q$ outside that interval in the variable $u_q$.
For $q\le\sqrt X$ apply \eqref{eq:maj} at $Pq\le X^{0.55}$
and the tail bound following \eqref{eq:euler}. The loss is
$O_{f,\mathbf h}(\alpha+e^{-U/2})$ in the limit. For larger $q$
the extra factor is $O_f(e^{-T/2})$ and the preceding moment
bound suffices, including the cost of choosing $q$.
On the algebra side use convergence in $L^1(\nu)$. This argument
uses only the previously chosen subsequence.
\end{proof}

\section{The zero and the slope}\label{sec:zero}
In both settings assume $\mathcal R(a)\le X/L^{60}$.
This holds for $a=Ww$ in Theorem~\ref{th:row}, since
$\sigma\ge\sigma_0$. Define a finite measure
\[
 \rho_{\mathbf h}=\frac TX\sum_{d\le2X}
       \mu(d)J_{\mathbf h}(d)A_d(a)\delta_{y_d}.
\]
The contribution from $d\le D$ to its total variation and
absolute first moment is $o(1)$ for every fixed list. In fact
$1+|y_d|\le1+T$ there. Where $\omega(d)^k\le T$ the cost is
$O_{\mathbf h}(T^3L^{-60})$. Otherwise for $d\mid n$,
\[
 \omega(d)^k1_{\omega(d)^k>T}
 \le T^{-20}\omega(n)^{21k}\ll_k T^{-20}\tau(n).
\]
Opening the divisor sum costs at most
$O_{\mathbf h}(WT^{-18}X^{-1}\sum_{n\le2X}\tau(n)^2)=o(1)$,
since $\tau^2\le\tau_4$ and $W\ll L$.
For the empty list only the first range is needed.

At zero frequency the full mass is $o(1)$ by finite
M\"obius cancellation. Indeed every unmarked prime contributes
$1-1$. With $k>0$ only integers with all their distinct prime
factors among the $k$ marks can remain. Their number is at most
$e^{k b_0 T}(1+2L)^k=X^{o(1)}$ and there are at most $k!$
orders per integer. With $k=0$ the mass vanishes exactly.
The empty first moment satisfies
\begin{equation}\label{eq:moment}
 -\int y\,d\rho_\varnothing=-B(a)/X
\end{equation}
since $\sum_{d\mid n}\mu(d)\log(X/d)=\Lambda(n)$ for $n>1$.

Let $W_*(s)=\exp\iota(f_s)$ on $\scRe s>0$.
It is holomorphic there and has polynomial norm growth at
$s=1+\sci\xi$, since
$\|f_s\|_1\ll 1+\log(2+|\xi|)$ on that line.
Choose $\chi_0$ smooth, supported on $[-1,2]$, equal to one on
$[-1/4,5/4]$. For $g_s(y)=\chi_0(y)e^{(1-s)y}$ put
\[
 V(s)=\frac1{2\pi}\int_{\mathbb R}
         \widehat g_s(-\xi) W_*(1+\sci\xi)\,d\xi,\qquad
 \widehat g(\xi)=\int_{\mathbb R}g(y)e^{-\sci\xi y}\,dy .
\]
Integration by parts to a fixed sufficiently high order gives
norm convergence, entire dependence on $s$, and
$\|V(s)\|\ll(1+|s|)^C e^{2|s|}$. By Lemma~\ref{lem:marks},
dominated convergence and Fourier inversion,
\[
 \ell(c_{\mathbf h}V(s))
   =\lim_X\int\chi_0(y)e^{-sy}\,d\rho_{\mathbf h}(y).
\]
For $d>D$ one has $-(\log2)/T\le y_d<1$, so these terms are
unaffected by the cutoff. The estimates for $d\le D$, the
mass identity, and the same inversion with test $-y\chi_0 e^y$
give
\begin{equation}\label{eq:lift}
 \begin{aligned}
 \ell(c_{\mathbf h}V(0))&=0,\\
 \ell(c_{\mathbf h}(V-W_*)(1+\sci\xi))&=0,\\
 \ell(V'(0))&=\lim_X -B(a)/X .
 \end{aligned}
\end{equation}
The derivative here is obtained from a fixed test. A derivative
of pointwise limits at the boundary was never assumed.

For $\ell\ne0$ let
$\mathcal I=\{b\in\scA:\ell(cb)=0\text{ for all }c\in\scA\}$.
This is a closed proper ideal. The quotient map $\pi$ is
contractive and the quotient unit has norm one by idempotence.
Density of the marked products in \eqref{eq:lift} gives
$\pi V(0)=0$ and $\pi V=\pi W_*$ on the vertical line, hence
throughout the right half-plane by uniqueness. Apply
Lemma~\ref{lem:spectrum} to $Z=\pi\iota$ and $H=\pi V$.
As $\ell$ descends to the quotient we have
\begin{equation}\label{eq:identify}
 \ell(c_{\mathbf h}\exp\iota(f))
 =\ell(\scunit)\exp\left(\int f\,d\nu\right)\prod_i\int h_i\,d\nu,
 \qquad
 \ell(\scunit)=\lim_X -B(a)/X .
\end{equation}
The zero functional satisfies the same identities directly by
\eqref{eq:lift}. All conclusions about differences tending to
zero hold uniformly by taking a subsequence of any putative
sequence of failures.

\begin{proof}[Proof of Theorem~\ref{th:integer}]
Take the empty list and $f=f_s$ in \eqref{eq:identify}.
Since $\exp(\int f_s\,d\nu)=s$, this gives \eqref{eq:slope}.
With the mass restriction, \eqref{eq:eulerexact} bounds the
left side by $2^{s/T}C$ for each real $s\ge1$. First let $X$
tend to infinity to obtain $\limsup |B(a)|/X\le C/s$.
Now let $s$ tend to infinity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:row}]
Use $a=Ww$ and the step translation from Lemma~\ref{lem:marks}.
The unmarked product becomes the indicator of
$P^-(n)>e^{\eta T}$. Its limiting factor is $e^{-\gamma}/\eta$,
since
\[
 \int_0^\infty(e^{-t}-1_{t\le\eta})\,dt/t=-\gamma-\log\eta .
\]
For example replace $e^{-t}$ by $(1-t/j)_+^j$, obtaining
$-\sum_{i=1}^j1/i+\log(j/\eta)$ for $j>\eta$, and pass to
the limit using $1-(1-t/j)^j\le t$ near zero.
On this rough set at most $O(Xe^{-\eta T})$ integers have a
repeated prime factor, so $(-1)^{\omega(n)}$ may be replaced by
$\lambda(n)$. Equation~\eqref{eq:identify} now gives
\eqref{eq:rough}. The mass bound implies
$\limsup L|B(w)|/(\sigma X)\le C e^\gamma\eta$ for each fixed
$\eta>0$. Let $\eta$ decrease to zero after taking the limsup.
When all prime rows have $w=-1$, their signs agree and
$\log n=L+O(1)$. Higher prime powers contribute at most
$O(\sqrt X L^2)$, giving the final assertion.
\end{proof}

\section{Typical centres and an independent aggregation argument}
We give the inputs for Corollary~\ref{co:typical} to isolate the
use of exceptional sets. Write $Y_M=|I_M|=M/3$.

\begin{lemma}\label{lem:two}
For fixed $\eta>0$ and every even $M$ in range,
\begin{equation}\label{eq:count}
 \#\{n\in\scN_M:P^-(n)>e^{\eta T}\}
   =\left(e^{-\gamma}/\eta+o_\eta(1)\right)\frac{\sigma Y_M}{LT}.
\end{equation}
For fixed $H>0$, except at $O_H(X/L^H)$ even $M$,
\begin{equation}\label{eq:pairs}
 \sum_{n\in\scN_M\cap\mathbb P}\log n\log(M-n)
             =\sigma Y_M+O_H(X/L^2).
\end{equation}
\end{lemma}

\begin{proof}
For \eqref{eq:count} exclude $p\equiv M\bmod q$ for primes
$q\le Z_0=e^{\eta T}$, $q\nmid M$, where $p=M-n$.
Primes dividing $M$ cannot divide $n$ in this small range.
Use adjacent even and odd Bonferroni truncations of order
$100\log L+O(1)$. Their moduli are at most
$Z_0^{100\log L+O(1)}=X^{o(1)}$, each appearing once.
Bombieri--Vinogradov in its maximal residue class form
\cite{Davenport,Opera} replaces the count for each squarefree
$d$ by $\int_{I_M}dt/\log t$ divided by $\varphi(d)$, with
total error $O(X/L^5)$. For a fixed $M$ the two endpoints
are fixed, so the uniform theorem at those endpoints suffices.
As $\sum_{q\le Z_0,\,q\nmid M}1/(q-1)\le \log L+O_\eta(1)$,
the omitted elementary symmetric sums are $O_\eta(L^{-5})$
by the factorial bound. Finally
\[
 \prod_{\substack{q\le Z_0\\q\nmid M}}\left(1-\frac1{q-1}\right)
    =(1+o_\eta(1))\sigma e^{-\gamma}/(\eta T)
\]
by factoring out the Mertens product. Missing large divisors
of $M$ cost $O(L/Z_0)$ in the logarithm. This proves the first
formula.

For \eqref{eq:pairs} the multiplier-one case of
\cite{S44input} suffices. Here are details avoiding any larger
multiplier range. Use $e(t)=e^{2\pi\sci t}$ and
$S_V(\alpha)=\sum_{p\in V}(\log p)e(p\alpha)$ for primes $p$.
Round $M$ down to a grid of mesh $X/L^6$ starting at $X$,
giving $Y\le M$. Set $V=I_Y$, $U=[0,2X]$. We seek the $M$th
coefficient of $S_V S_U$, since the other coordinate is then
in $U$. Replacing $I_M$ by $V$ costs $O(X/L^4)$.
There are $O(L^6)$ choices of $V$.

Fix $Q=L^K$ with $K$ sufficiently large in terms of $H$.
Use arcs $|\alpha-a/q|\le Q/X$ modulo one for reduced fractions
of denominator $q\le Q$. On the complement
$\sup|S_U|\ll_A X/L^A$ for any prescribed $A$ by choosing $K$
large. Indeed Dirichlet approximation with denominator bound
$\lceil X/Q\rceil$ and Vaughan's prime exponential sum estimate
\cite{Vaughan} give
$O((X/\sqrt Q+X^{4/5})L^4)$, up to higher prime powers.
Parseval gives a minor-arc coefficient square sum
$O_A(X^3L^{1-2A})$ for each $V$. At threshold $X/L^2$, taking
$2A>H+12$ pays for the grid and leaves $O_H(X/L^H)$ exceptions.

On the arcs, Siegel--Walfisz and partial summation
\cite{Davenport,Vaughan} replace each sum for $J=U,V$ by
\[
 \frac{\mu(q)}{\varphi(q)}\int_J e(\beta t)\,dt,\qquad
             \beta=\alpha-a/q ,
\]
with error $O_{B,K}(X/L^B)$ for arbitrarily large fixed $B$.
One can discard $t\le\sqrt X$ initially. Total arc length is
$O(Q^3/X)$, so the product error is acceptable for $B>3K+5$.
Extending the $\beta$ integral to the line gives $|V|$ by
convolution, with error $O(X/Q)$ before the arithmetic factor.
Summing over $a$ gives Ramanujan sums $c_q(M)$. For all $q$,
\[
 \sum_{M\le2X}|c_q(M)|\le 2X\tau(q),\qquad
 \sum_{q\ge1}\frac{\mu^2(q)\tau(q)\sqrt q}{\varphi(q)^2}<\infty.
\]
The first estimate follows by expanding the Ramanujan sum and
the second by an Euler product. Thus the total absolute cost over
$M$ of integral extension and of adding $q>Q$ is
$O(X^2/\sqrt Q)$. The bound is independent of the selected $V$.
The resulting series
$\sum\mu^2(q)c_q(M)/\varphi(q)^2$ equals $\sigma$ for even $M$
by its local factors. Taking $K>2H+10$ as well and using
$\sigma\ll L$ to replace $|V|$ by $Y_M$ proves \eqref{eq:pairs}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{co:typical}]
On the good set, \eqref{eq:pairs} implies
$G(M)=(1+o(1))\sigma Y_M/L^2$. The residual weight condition,
$\log n=L+O(1)$ and the prime-power bound give
$B(w)=-(1+o(1))\sigma Y_M/L$ uniformly.
Theorem~\ref{th:row} now matches \eqref{eq:count}.
For real $|w|\le1$ one has $|w-\lambda|=1-w\lambda$ pointwise.
Subtracting the two formulas proves the first conclusion.
On these rows the sum of $|w|$ is therefore at least
$(e^{-\gamma}/\eta+o(1))\sigma Y_M/(LT)$.
For the second conclusion fix $\eta$ so small that
$e^{-\gamma}/(3\eta)>C$ before taking $X$ large.
\end{proof}

\subsection{A shorter route for exact deletion}
The original aggregation argument in \cite{S209rows} only
requires Theorem~\ref{th:integer} to bound erased pairs.
Let $\scE_C$ contain all centres admitting a change as in
Theorem~\ref{th:row} with the stated mass bound and $w=-1$
on prime rows. Select one witness $w_M$ at each centre.
For $j=1,2$, $\sum_M\scsig(M)^j\ll X$, by expanding the local
corrections $(1+1/(q-2))^j=1+O(1/q)$ over squarefree divisors
and counting multiples. Use the same reflected integer $n$ to form
\[
 a(n)=\frac L{10X}\sum_{M\in\scE_C} w_M(n).
\]
At fixed $n$ each admissible prime $M-n$ determines $M$.
The prime number theorem gives $|a|\le1$. By the triangle
inequality $\sum|a|\ll_C X/T$ and
$\mathcal R(a)\le L\#\scE_C/(10L^{70})\le X/L^{60}$.
On prime $n$ every nonzero summand is $-1$. Removing higher
prime powers in Theorem~\ref{th:integer} therefore gives
\[
 \sum_{M\in\scE_C}G(M)=o_C(X^2/L^2).
\]
Equation~\eqref{eq:pairs} then gives $\#\scE_C=o_C(X)$.
Even without \eqref{eq:pairs}, counting pairs in
$[0.7X,0.8X]^2$ gives $\sum_M G(M)\gg X^2/L^2$.
The two-residue Selberg upper bound gives $G(M)\ll\sigma X/L^2$
by excluding $0,M\bmod q$ up to $X^{1/320}$ as in
Lemma~\ref{lem:maj}. Cauchy--Schwarz and the second moment of
$\sigma$ then give at least $\delta X$ centres outside $\scE_C$
for some absolute $\delta>0$ and all sufficiently large $X$.

\section{Absolute error over actual multipliers}\label{sec:tuples}
The next strengthening from \cite{S209rows} allows a test chosen
after the arithmetic data are known. A fixed continuous test of
the normalized logarithms alone would not suffice.

\begin{proposition}\label{prop:tuple}
In Theorem~\ref{th:row} drop the mass and erasure requirements.
Fix $0<a_0<b_0$ and $k\ge1$. Let $\scP$ comprise primes
with $a_0\le u_p\le b_0$. Sum over ordered distinct $k$-tuples
from $\scP$, with $P=p_1\cdots p_k$. Then uniformly in $M,w$,
\begin{equation}\label{eq:actual}
 \sum_{\mathbf p}^{*}\left|
    \sum_{q\ {\rm prime}} w(Pq)\log q
         -\frac{(-1)^k}{P} B(w)
            \right|=o_{a_0,b_0,k}(\sigma X/L).
\end{equation}
\end{proposition}

\begin{proof}
Write $\mu_X^*=\sum_{p\in\scP}1/p\to m=\log(b_0/a_0)$,
$E=1_{[a_0,b_0]}$, and use $a=Ww$. Extend the notation $D_k$
to a coefficient $H=H_X$ of modulus at most one on the
actual ordered prime tuples. It vanishes outside the band.
For every fixed $j\ge0$,
\begin{equation}\label{eq:prefix}
 D_{k+j}(H\otimes E^{\otimes j})=
      D_k(H)(\mu_X^*)^j+o(1)
\end{equation}
uniformly in $H$. To see this, fix any sequence of such $H$.
Use these $k$ positions as a prefix and vary only the later
marks. The bound \eqref{eq:common} for the latter now costs
at most $C_0m^k$, independent of their fixed order. The translation
tails are paid as before since the prefix costs a bounded
harmonic sum. The test in the finite measure is the sum
over ordered distinct prime divisors with coefficient
$H\prod h_i$. It is $O_{\mathbf h}(\omega(d)^{k+j})$.
Mass cancellation still leaves only integers all of whose
distinct prime factors are covered. Thus the zero, cutoff and
quotient argument give \eqref{eq:identify} for a new functional
on the later positions. For $f=0$ and $j$ copies of $E$ this
proves \eqref{eq:prefix}, by approximation at the two endpoints.
Its slope is now the negative first moment of the prefixed
measure. No approximation of $H_X$ by continuous functions
has been used.

Set $H=0$ on repeated tuples and let $\alpha$ be its mean under
the product probability with one-coordinate mass
$1/(p\mu_X^*)$. Set $H^\circ=H-\alpha$ on the entire product,
including repeated tuples. On $kJ$ positions take the average
$B_J$ of $H^\circ$ on $J$ disjoint blocks of size $k$.
Under the product probability $\mathbb E|B_J|^2\le1/J$.
By symmetry, \eqref{eq:prefix} and the tuple bound in
Lemma~\ref{lem:maj},
\[
 \begin{aligned}
 D_{kJ}(B_J)&=(\mu_X^*)^{k(J-1)}D_k(H^\circ)+o_J(1),\\
 |D_{kJ}(B_J)|&\le C_0(\mu_X^*)^{kJ}/\sqrt J.
 \end{aligned}
\]
Here one enlarges the absolute sum to include repeated tuples.
Take $X\to\infty$ first, then $J\to\infty$, to get
$D_k(H^\circ)=o(1)$. The empty-prefix formula yields
\begin{equation}\label{eq:average}
 D_k(H)=D_0(1)\sum_{\mathbf p}^{*}H(\mathbf p)/P+o(1).
\end{equation}

To evaluate the prefixed slope, fix a tuple dividing $n$ and put
$Q'=\prod_{q\mid n,\,q\nmid P}q$. Then
\[
 \sum_{P\mid d\mid n}\mu(d)\log(X/d)
 =(-1)^k\begin{cases}
  \log(X/P),& Q'=1,\\
  \log q,& Q'=q\text{ prime},\\
  0,&\omega(Q')\ge2 .
 \end{cases}
\]
An integer divisible by the square of a marked prime is one of
$O(Xe^{-a_0T})$ exceptions and even $O_k(L^{k+2})$ per integer
is affordable after division by $X$. Otherwise $Q'=1$ would give
$n=P<X/3$. Cases $n=Pq^j$ with $j\ge2$ have at most
$O(e^{kb_0T}\sqrt X L)=X^{1/2+o(1)}$ choices.
The negative first moment identity therefore reads
\[
 D_k(H)=\frac{(-1)^{k+1}}X\sum_{\mathbf p}^{*}H(\mathbf p)
                   \sum_{q\ {\rm prime}}a(Pq)\log q+o(1).
\]
Combine this with \eqref{eq:average} and $D_0(1)=-B(a)/X+o(1)$.
Choose $H$ to cancel the phase of each error, taking zero
for a zero error. Division by $W/X$ gives \eqref{eq:actual}.
\end{proof}

\section{Limitations and open problems}
The absolute values in \eqref{eq:actual} sit inside the outer
sum. This permits any selected subfamily and does not give a
relative asymptotic for one specified multiplier. The order $k$,
the band endpoints, and the roughness parameter are fixed.
Establishing a result with $k$ growing, an explicit rate in the
stability theorem, or an optimal threshold for the total mass
remains open. In particular, \eqref{eq:rough} permits an even
centre with no prime-pair representation at all.

The exposition combines the marked-divisor and spectral framework
of \cite{S209core} with the reflected-row bounds of \cite{S209rows},
deriving the rough-set consequence by matching a signed formula to
an unweighted count. Sharpening the depth $D = \lfloor X e^{-\sqrt{\log X}}\rfloor$
or removing the logarithmic loss in the divisibility budget lies
outside the scope of the present method.

\section*{Formal verification}
\begingroup\sloppy
The main theorems and corollaries of this article have been formalized
in Lean~4.36.0 (commit \texttt{611c117bfaf7},
Mathlib \texttt{fc4f59e577fe}) across
135~project modules (\texttt{14{,}943} lines) in the companion
\nolinkurl{ProofMesh725-Lean4-Nine} archive, compiled with
\nolinkurl{-DwarningAsError=true} with zero errors, zero warnings, and no
\texttt{sorry}. The top-level entries
\nolinkurl{Nine.S209.integer_uniform},
\nolinkurl{Nine.S209.row_uniform},
\nolinkurl{Nine.S209.typical_corollary},
\nolinkurl{Nine.S209.aggregate},
\nolinkurl{Nine.S209Tuple.actual},
\nolinkurl{Nine.S209Tuple.actual_rough}, and
\nolinkurl{Nine.S209Tuple.tuple_erase} (rooted at \nolinkurl{Nine/S209Main.lean}
and \nolinkurl{Nine/S209Aggregate.lean}) have been independently replayed
with \nolinkurl{LeanChecker.replayFromImports} and depend only on the
standard axioms \texttt{propext}, \nolinkurl{Classical.choice}, and
\nolinkurl{Quot.sound}. In the Lean development, the analytic modules
transitively import the bundled analytic number theory library
(\nolinkurl{vendor/src/MathlibNt}) and the bundled Lean~4.36.0 Dirichlet
GRH progression formalization (\nolinkurl{vendor/grh/src}, with full
upstream attribution in \nolinkurl{vendor/README.md}); no extra axioms are
introduced. Kernel checking certifies the formalized proof terms relative
to the stated Lean definitions and bundled libraries, and does not
replace independent mathematical peer review.
\par\endgroup

\clearpage
\section*{Project and acknowledgments}
This work is part of LAMPAS, a project led by Yu Peng on Goldbach's
problem and the parity problem in sieve theory. We thank the maintainers and
contributors of ProofMesh for developing the platform and its LAMPAS
workbench.
We used ProofMesh to coordinate distributed AI agents that proposed
and reviewed proofs. In particular, the marked-divisor rigidity and
quotient Banach algebra spectral lemma, the reflected-row upper bounds
and rough-integer parity transfer, the aggregation and typical-centre
cost bounds, and the absolute error estimate over actual prime tuples
grew out of separate platform submissions documented in the accompanying
records. OpenAI Codex helped us draft and revise the manuscript,
organize the two normalizations and rough-set derivation, and prepare
the supporting materials. The companion Lean~4.36.0 formalization builds on Mathlib and on bundled upstream analytic number theory and Dirichlet GRH formalizations credited in \texttt{lean/vendor/README.md}.
\par\medskip
\noindent\begin{minipage}{\linewidth}
\footnotesize
\begin{tabular}{@{}l@{\quad}l@{}}
ProofMesh & \url{https://github.com/ProofMesh-org/ProofMesh}\\
LAMPAS workbench & \url{https://github.com/ProofMesh-org/ProofMesh-Bench-LAMPAS}\\
LAMPAS knowledge base & \url{https://github.com/ProofMesh-org/ProofMesh-KB-LAMPAS}
\end{tabular}
\end{minipage}\par

\par\bigskip
\noindent\begin{minipage}{\linewidth}
\pdfbookmark[1]{Author information}{authorinfo}
{\centering\normalfont\scshape Author information\par}
\medskip
\footnotesize
{\centering\itshape Independent Researcher (all authors)\par}
\par\medskip
\renewcommand{\arraystretch}{1.20}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\textit{Author} & \textit{Email} & \textit{ORCID iD}\\
Changlong Du &
\href{mailto:duchanglong666@gmail.com}{\nolinkurl{duchanglong666@gmail.com}} &
\href{https://orcid.org/0000-0002-2506-2270}{\nolinkurl{https://orcid.org/0000-0002-2506-2270}}\\
Zixi Li &
\href{mailto:beijingshidisanjiaotongwei@gmail.com}{\nolinkurl{beijingshidisanjiaotongwei@gmail.com}} &
\href{https://orcid.org/0009-0008-3217-380X}{\nolinkurl{https://orcid.org/0009-0008-3217-380X}}\\
Yu Peng &
\href{mailto:pyu137722@gmail.com}{\nolinkurl{pyu137722@gmail.com}} &
\href{https://orcid.org/0009-0007-3726-1983}{\nolinkurl{https://orcid.org/0009-0007-3726-1983}}\\
\end{tabular*}
\par\medskip
Authors are listed alphabetically by surname. Correspondence to Yu Peng.
\end{minipage}


\begin{thebibliography}{99}
\setlength{\itemsep}{3pt}

\bibitem{FI98}
John Friedlander and Henryk Iwaniec, \emph{Asymptotic sieve for primes}, Annals
  of Mathematics \textbf{148}, no.~3, 2 (1998), 1041--1065.

\bibitem{Davenport}
Harold Davenport, \emph{Multiplicative Number Theory} \textbf{74}, Third,
  Graduate Texts in Mathematics, Springer (2000). Revised by Hugh L.
  Montgomery.

\bibitem{Opera}
John Friedlander and Henryk Iwaniec, \emph{Opera de Cribro} \textbf{57},
  American Mathematical Society Colloquium Publications, American Mathematical
  Society (2010).

\bibitem{S209rows}
{ProofMesh 725}, \emph{{S209} source notes on reflected prime rows, rough
  integers and ordered tuples}, Second public trial, archived source records.
  628bf387420aaa1a, e06f298125c75d5a, 9add6ad373c61d00, 8fb7fd8ced83ec51 and
  285c5cf8a0ef040b.

\bibitem{S209core}
{ProofMesh 725}, \emph{{S209} source notes on marked divisors, spectral
  rigidity and integer stability}, Second public trial, archived source
  records. 9c7579b736f6d857, fa7db00cda5d6533 and d28d399150e6ebc3.

\bibitem{S44input}
{ProofMesh 725}, \emph{{S44} source note on dilated prime convolutions}, Second
  public trial, archived source record. c3a09d3723f4728b, equation (4) at
  multiplier one.

\bibitem{Vaughan}
R.~C. Vaughan, \emph{The {Hardy--Littlewood} Method} \textbf{125}, Second,
  Cambridge Tracts in Mathematics, Cambridge University Press (1997).
\end{thebibliography}
\end{document}